\documentclass[12pt,reqno,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A local limit theorem for the norm cocycle under a second moment assumption},pdfauthor={OpenAI},pdfsubject={Random matrix products on real projective space},pdflang={en}}
\newcommand{\revision}[1]{{\color{black}\hypersetup{linkcolor=black,citecolor=black}#1}}
\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\cali}[1]{\mathscr{#1}}
\newcommand{\Cc}{\cali{C}}
\newcommand{\E}{\mathbf E}\newcommand{\Prob}{\mathbf P}
\newcommand{\Proj}{\mathbb P}\newcommand{\Leb}{\mathrm{Leb}}
\newcommand{\Pc}{\mathcal P}\newcommand{\Hh}{\mathscr H}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rd}{\,\mathrm d}\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\GL}{\operatorname{GL}}\newcommand{\SL}{\operatorname{SL}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\indic}[1]{\one_{#1}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\title[Local limit theorems for products of random matrices]{Local limit theorems for products of random matrices under a second moment assumption}
\author{OpenAI}
\date{Research draft, 13 December 2026}
\subjclass[2020]{Primary 60B15; Secondary 60F05, 60B20}
\keywords{Products of random matrices, norm cocycle, local limit theorem, projective space, Fourier transform}
\begin{abstract}
We prove a local limit theorem for the joint distribution of the logarithmic
growth of a vector and its final direction under products of independent,
identically distributed matrices in $\GL_d(\R)$. We assume strong
irreducibility, proximality and a finite second moment of
$\log\max\{\norm g,\norm{g^{-1}}\}$. The estimate is uniform in the initial
direction and in all translates of a compactly supported continuous test
function.  We also establish local limit
theorems for the logarithm of the absolute value of a matrix coefficient
and for the logarithm of the operator norm.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
A product of random matrices changes both the length and the direction
of a vector. We study its final direction and the probability that its
logarithmic length lies in a moving interval of fixed length.

Let $V:= \R^d$, $d\ge2$, with its Euclidean norm, and put $G:= \GL(V)$.
Let $g_1,g_2,\ldots$ be independent matrices with common law $\mu$ on $G$.
Write $S_0:= I_d$ for the identity matrix and
$$S_n:= g_n\cdots g_1 \quad\text{for}\quad n\ge1.$$ For $v\in V\setminus\{0\}$,
let $[v]:= \R v$ be the line spanned by $v$.
For $x:= [v]$, the projective action is $gx:= [gv]$.
The norm cocycle records the logarithmic change in length,
\begin{equation}\label{eq:cocycle}
 \sigma(g,x):= \log\frac{\norm{gv}}{\norm v}.
\end{equation}

\subsection{Assumptions and main result}
Let $\Gamma_\mu$ be the closed semigroup generated by $\supp\mu$.
Throughout the paper we make three assumptions.
\begin{itemize}
\item[(i)] $\Gamma_\mu$ is \emph{strongly irreducible}. It preserves no finite
union of nonzero proper linear subspaces of $V$.
\item[(ii)] $\Gamma_\mu$ is \emph{proximal}. It contains a matrix with a simple
eigenvalue of modulus strictly larger than the moduli of all its other eigenvalues.
\item[(iii)] The logarithmic second moment is finite,
\begin{equation}\label{eq:moment}
 \int_G(\log N(g))^2\rd\mu(g)<\infty,\qquad
 N(g):= \max\{\norm g,\norm{g^{-1}}\}.
\end{equation}
\end{itemize}

Let $\nu$ be the unique $\mu$-stationary probability measure on
$\Proj^{d-1}$ and write $$\nu(\varphi):= \int\varphi\rd\nu.$$
Denote the first two Lyapunov exponents by $\lambda_1>\lambda_2$, where
$$\lambda_1:= \lim_{n\to\infty}n^{-1}\E\bigl[\log\norm{S_n}\bigr].$$
For an initial line $x$, we consider the terminal line $S_nx$ and the centered norm cocycle
\[
 Y_n^x:= \sigma(S_n,x)-n\lambda_1.
\]
Write $\varrho^2$, with $\varrho>0$, for the variance of the Gaussian limit of
$Y_n^x/\sqrt n$ in Theorem~\ref{thm:clt}.

\begin{maintheorem}[Local limit theorem with a terminal direction]\label{thm:main}
Under \textup{(i)--(iii)}, for every $F\in \Cc_c(\R\times\Proj^{d-1})$,
\begin{equation}\label{eq:jointllt}
 \varrho\sqrt{2\pi n}\,\E\bigl[F(t+Y_n^x,S_nx)\bigr]
 =e^{-t^2/(2\varrho^2 n)}
   \int_{\R\times\Proj^{d-1}}F(s,z)\rd s\rd\nu(z)+o(1)
\end{equation}
as $n\to\infty$, uniformly in $t\in\R$ and $x\in\Proj^{d-1}$.
\end{maintheorem}

The real coordinate in the limiting integral carries Lebesgue measure,
while the direction carries the stationary law. Approximating an interval
indicator from both sides gives the following consequence.

\begin{corollary}[Interval probabilities for the norm cocycle]\label{cor:interval}
Let $I$ be a bounded interval with endpoints $b_1<b_2$, and let
$\varphi\in \Cc(\Proj^{d-1})$. Under \textup{(i)--(iii)},
\begin{equation}\label{eq:interval}
 \varrho\sqrt{2\pi n}\,\E\!\left[\varphi(S_nx)
 \indic{\{t+Y_n^x\in I\}}\right]
 =(b_2-b_1)e^{-t^2/(2\varrho^2 n)}\nu(\varphi)+o(1)
\end{equation}
as $n\to\infty$, uniformly in $t\in\R$ and $x\in\Proj^{d-1}$.
The interval may be open, closed or half-open.
\end{corollary}

Here $\one_I$ is the indicator of $I$, and $\one$ denotes the constant
function one. We write $\Leb$ for Lebesgue measure on $\R$, so
$\Leb(I)=b_2-b_1$. For $t=0$ and
$\varphi=\one$, the probability is asymptotic to
$(b_2-b_1)/(\varrho\sqrt{2\pi n})$. An $O(n^{-1/2})$ bound on the
error in a normal approximation to the distribution function would
therefore be too coarse to give the asymptotic. The error in
\eqref{eq:interval} is absolute after normalization, even for translates
with $|t|/\sqrt n\to\infty$, where the main term tends to zero.

\subsection{Background and proof strategy}
Le Page~\cite{LP} developed the spectral approach to local limits for
random matrix products under an exponential moment assumption.
For non-elementary walks on $\SL_2(\C)$, Dinh, Kaufmann and Wu
\cite[Theorem~A]{DKW23} proved a joint local limit theorem on
$\R\times\Proj^1(\C)$ under a second moment assumption. We use their
formulation and their final approximation argument. For real matrices
in arbitrary dimension, we obtain the Fourier estimates by decomposing
the product into independent blocks.

For a Lipschitz terminal weight $\varphi$ and any $T>0$, the key estimate is
\[
 \sqrt n\int_{-T}^T\sup_x
 \left|\E\bigl[e^{\mathrm{i}\xi Y_n^x}\varphi(S_nx)\bigr]
       -e^{-\varrho^2 n\xi^2/2}\nu(\varphi)\right|\rd\xi
 \longrightarrow0.
\]
On $|\xi|\le R/\sqrt n$ with $R$ fixed, Section~\ref{sec:markov}
combines the central limit theorem of Benoist and Quint~\cite{BQ}
with convergence to stationarity. For $R/\sqrt n<|\xi|\le T$ we bound
the contribution by a Gaussian tail in $R$ and an error tending to zero
with $n$.

In Section~\ref{sec:blocks} we alternate blocks of lengths $j$ and $m$.
Replacing each block of length $m$ by its leading singular term leaves
one scalar matrix coefficient for each intervening block of length $j$.
\revision{With $m:= \lfloor n^{4/5}\rfloor$, the deviation estimates in
Section~\ref{sec:preliminaries} give a total replacement error of
$o(n^{-3/5})$, hence $o(n^{-1/2})$.}

Section~\ref{sec:phase} chooses $j$ to obtain cancellation. Near zero,
$j$ is of order $|\xi|^{-2}$, so the central limit theorem applies to
one block. On a compact band away from zero, a single length works
throughout the band. Here we use the coefficient theorem of
Dinh, Kaufmann and Wu~\cite[Theorem~B]{DKW24} for an auxiliary law.
The comparison costs a factor that depends on the block length, which
is why we make it at a fixed length. Section~\ref{sec:freq} integrates
the resulting estimates, and Section~\ref{sec:llt} completes the proof by
Fourier inversion and approximation from above and below.

We give two applications of Theorem~\ref{thm:main}.
In Section~\ref{sec:coefficients} we pass from the norm cocycle to a
matrix coefficient by translating the real coordinate by a function
of the terminal direction. The main difficulty is to control this
translation near a projective hyperplane. In Section~\ref{sec:opnorm}
we approximate the operator norm of $S_n$ by its value on a unit
vector determined by the first $m$ factors. Conditioning on these
factors then reduces the problem to Corollary~\ref{cor:interval}.

\section{Preliminaries}\label{sec:preliminaries}
\subsection{Independent blocks}\label{sec:probability}
We denote probability and expectation by $\Prob$ and $\E$, respectively.
The product $S_n$ has law $\mu^{*n}$, the $n$th convolution power of $\mu$. Set $\mu^{*0}:= \delta_{I_d}$.

\begin{definition}[Products over time intervals]
For $0\le p\le q$ set $S_{q,p}:= g_q\cdots g_{p+1}$, with $S_{p,p}:= I_d$.
Then $S_q=S_{q,p}S_p$ and $S_{q,p}$ has law $\mu^{*(q-p)}$.
Products over disjoint intervals of indices are independent.
\end{definition}

\begin{remark}[Order of integration]\label{rem:product-integration}
Suppose that $H,B_1,\ldots,B_k,A_1,\ldots,A_k$ are independent blocks
of $S_n$. For each $i$ let $h_i$ be a bounded Borel function of $A_i$
and $H,B_1,\ldots,B_k$. By independence and Fubini's theorem,
\[
 \E\!\left[\prod_{i=1}^k h_i\,\middle|\,H,B_1,\ldots,B_k\right]
 =\prod_{i=1}^k\E[h_i\mid H,B_1,\ldots,B_k].
\]
In Proposition~\ref{prop:factor} the functions $h_i$ involve singular
directions of the $B_i$. Conditioning on these blocks fixes the shared
directions before we integrate over the $A_i$.
\end{remark}

\subsection{Projective geometry and the cocycle}
We identify the dual space with $V$ by the Euclidean inner product.
For a nonzero $f\in V$, the line $y:= [f]$ determines the
projective hyperplane $y^\bot:= \{[v]:\ip fv=0\}$.
In statements involving matrix coefficients, $x$ denotes the initial
line, $y$ the normal line and $z$ a terminal line.

\begin{definition}[Distances]\label{def:projective}
For nonzero $v,w,f\in V$ put
\[
 d_{\Proj}([v],[w]):= \frac{\norm{v\wedge w}}{\norm v\,\norm w},
 \qquad
 \delta([v],[f]):= \frac{|\ip fv|}{\norm f\,\norm v}.
\]
The first quantity is the sine of the angle between the lines.
The second is the distance from $[v]$ to $[f]^\bot$ in the metric $d_{\Proj}$.
\end{definition}

For $x$ and $y$ represented by nonzero vectors $v$ and $f$, respectively,
we use the normalization of \cite{DKW24} for the logarithm of the
absolute value of a matrix coefficient,
\begin{equation}\label{eq:coeffnormloss}
 \mathcal L(g,x,y):= \log\frac{|\ip f{gv}|}{\norm f\,\norm v}
 =\sigma(g,x)+\log\delta(gx,y).
\end{equation}
The equality follows by inserting $\norm{gv}$ in the numerator and
denominator. This normalization makes $\mathcal L$ independent of the
representatives of $x$ and $y$. We set $\log 0:= -\infty$.
When $gx\in y^\bot$, both sides of \eqref{eq:coeffnormloss} are thus
$-\infty$.

The space $\Proj^{d-1}$ is compact. We write $\Lip(\Proj^{d-1})$ for
the space of Lipschitz functions on $\Proj^{d-1}$, with norm and
seminorm
\[
 \norm\varphi_{\Lip}:= \norm\varphi_\infty+[\varphi]_{\Lip},\qquad
 [\varphi]_{\Lip}:= \sup_{x\ne y}\frac{|\varphi(x)-\varphi(y)|}{d_{\Proj}(x,y)}.
\]
Stationarity of $\nu$ means that for every continuous $\varphi$,
\begin{equation}\label{eq:stationary}
 \int_{\Proj^{d-1}}\int_G\varphi(gx)\rd\mu(g)\rd\nu(x)=\nu(\varphi).
\end{equation}
In particular, if the starting line is independent of the matrices and
has law $\nu$, then its image under $S_n$ also has law $\nu$.

The definition \eqref{eq:cocycle} gives
\begin{equation}\label{eq:ident}
 \sigma(hg,x)=\sigma(g,x)+\sigma(h,gx),\qquad
 |\sigma(g,x)|\le\log N(g).
\end{equation}
Thus $$Y_n^x=\sum_{i=1}^n(\sigma(g_i,S_{i-1}x)-\lambda_1).$$
The increments share the evolving direction, so their independence
does not follow from that of the matrices.

\subsection{Singular directions}
For each $g\in G$ choose a Borel singular value decomposition with
singular values $s_1(g)\ge\cdots\ge s_d(g)>0$ and paired unit right and
left singular vectors $v_g,u_g$ for $s_1(g)$. In particular,
\[
 gv_g=s_1(g)u_g,\qquad g^{\mathsf T}u_g=s_1(g)v_g,\qquad
 s_1(g)=\norm g.
\]
The induced map on $\wedge^2 V$ has norm $s_1(g)s_2(g)$, so
\[
 \frac{s_2(g)}{s_1(g)}=\frac{\norm{\wedge^2g}}{\norm g^2}.
\]
This identity turns deviation estimates for two norms into a bound on
the error of a rank-one approximation.

\subsection{Results of Benoist and Quint}
Under assumptions \textup{(i)--(iii)}, the stationary measure is unique and
$\lambda_1>\lambda_2$ by \cite[Remarks~4.3 and~4.4]{BQ}. The second
exponent is characterized by
\[
 \lambda_1+\lambda_2=\lim_{n\to\infty}\frac1n\E\bigl[\log\norm{\wedge^2 S_n}\bigr].
\]
We record the deviation estimates at moment order two.

\begin{proposition}[{\cite[Proposition~4.1, Corollary~4.2 and Lemma~4.8]{BQ}}]\label{prop:BQ}
\revision{For each $\eps>0$ there is a summable sequence of nonnegative
numbers $C_n(\eps)$, depending only on $\mu$ and $\eps$, such that
$nC_n(\eps)\to0$ as $n\to\infty$. For every $n\ge1$ and all nonzero
$v,f\in V$,}
\begin{equation}\label{eq:BQdev}
\begin{aligned}
 \mu^{*n}\bigl\{g\in G: \bigl|\log\norm g-n\lambda_1\bigr|\ge\eps n\bigr\}&\le C_n(\eps),\\
 \mu^{*n}\Bigl\{g\in G: \Bigl|\log\frac{\norm{gv}}{\norm v}-n\lambda_1\Bigr|\ge\eps n\Bigr\}&\le C_n(\eps),\\
 \mu^{*n}\Bigl\{g\in G: \Bigl|\log\frac{\norm{g^{\mathsf T}f}}{\norm f}-n\lambda_1\Bigr|\ge\eps n\Bigr\}&\le C_n(\eps),\\
 \mu^{*n}\bigl\{g\in G: \bigl|\log\norm{\wedge^2g}-n(\lambda_1+\lambda_2)\bigr|\ge\eps n\bigr\}&\le C_n(\eps).
\end{aligned}
\end{equation}

\revision{There are also a constant $c>0$ and a summable sequence of
nonnegative numbers $C_n$ such that $nC_n\to0$ as $n\to\infty$ and,
for every $n\ge1$ and all $x,y\in\Proj^{d-1}$,}
\begin{equation}\label{eq:BQtube}
 \begin{aligned}
 \mu^{*n}\bigl\{g\in G: d_{\Proj}(gx,[u_g])\ge e^{-cn}\bigr\}&\le \revision{C_n},\\
 \mu^{*n}\bigl\{g\in G: \delta(gx,y)\le e^{-cn}\bigr\}&\le \revision{C_n}.
 \end{aligned}
\end{equation}
\end{proposition}
\revision{The limits $nC_n(\eps)\to0$ and $nC_n\to0$ follow from the
truncation and martingale estimates in
\cite[proofs of Theorem~2.2 and Proposition~3.2]{BQ}, which yield
errors of order $o(n^{-1})$ under the second moment assumption.}

For the third estimate in \eqref{eq:BQdev}, apply the vector estimate
to the transpose law. An invariant proper nonzero subspace for all
transposes would give such a subspace for the original matrices by
taking orthogonal complements. Also, $S_n^{\mathsf T}$ has the law of
a product of $n$ independent transposes in reversed order, and
$\norm{S_n^{\mathsf T}}=\norm{S_n}$. Thus the top exponent is unchanged.
We may take a common summable bound for the four deviations by adding
their individual bounds. In both \eqref{eq:BQdev} and \eqref{eq:BQtube},
the bounds are uniform in the directions, although the exceptional sets
may depend on them.

\begin{theorem}[Uniform central limit theorem, {\cite[Theorem~4.11]{BQ}}]\label{thm:clt}
There exists $\varrho>0$ such that for each bounded continuous $h\colon\R\to\C$,
\begin{equation}\label{eq:clt}
 \lim_{n\to\infty}\sup_{x\in \Proj^{d-1}}\left|
 \E\bigl[h(Y_n^x/\sqrt n)\bigr]-\frac{1}{\varrho\sqrt{2\pi}}
 \int_{\R}h(s)e^{-s^2/(2\varrho^2)}\rd s
 \right|=0.
\end{equation}
\end{theorem}
Here we use the single real representation case of
\cite[Theorem~4.11(a),(c)]{BQ}. The nondegeneracy criterion applies
because the powers of a proximal element have unbounded image in
$\operatorname{PGL}(V)$. Indeed, the ratio of the largest to the
smallest eigenvalue modulus of these powers tends to infinity and is
unchanged by scalar multiplication.

\section{The central limit scale}\label{sec:markov}
\subsection{The terminal direction}
For $\xi\in\R$ and $\varphi\in \Cc(\Proj^{d-1})$, define the twisted Markov operator
\[
 \Pc_\xi\varphi(x):= \int_G e^{\mathrm{i}\xi\sigma(g,x)}\varphi(gx)\rd\mu(g).
\]
It is a contraction in the supremum norm. At $\xi=0$, $\Pc_0$ is the
Markov operator of the projective walk. Iterating and using the
cocycle identity \eqref{eq:ident} gives
\begin{equation}\label{eq:fourierkernel}
 \begin{aligned}
 &\Pc_\xi^n\varphi(x)=\int_G e^{\mathrm{i}\xi\sigma(g,x)}\varphi(gx)\rd\mu^{*n}(g),\\
 & e^{-\mathrm{i}n\lambda_1\xi}\Pc_\xi^n\varphi(x)=\E\bigl[e^{\mathrm{i}\xi Y_n^x}\varphi(S_nx)\bigr].
 \end{aligned}
\end{equation}
The second identity expresses the Fourier transform of the centered
cocycle with terminal weight $\varphi$.
At $\xi=0$ the first estimate in \eqref{eq:BQtube} lets us compare
walks started at two different lines.

\begin{lemma}[Stationary comparison]\label{lem:mix}
Let $c$ and $\revision{C_r}$ be as in \eqref{eq:BQtube}. For every $r\ge1$ and
$\varphi\in\Lip(\Proj^{d-1})$,
\begin{equation}\label{eq:mixbound}
 \norm{\Pc_0^r\varphi-\nu(\varphi)\one}_\infty\le
 2e^{-cr}[\varphi]_{\Lip}+4\norm\varphi_\infty \revision{C_r}.
\end{equation}
For every $\varphi\in \Cc(\Proj^{d-1})$, $\Pc_0^r\varphi\to\nu(\varphi)\one$ uniformly on $\Proj^{d-1}$.
\end{lemma}
\begin{proof}
Start two walks at $x$ and $y$ and use the same product $S_r$ for both.
By \eqref{eq:BQtube}, except on an event of probability at most $2\revision{C_r}$,
both $S_rx$ and $S_ry$ lie within $e^{-cr}$ of $[u_{S_r}]$. On the good event
their distance is therefore at most $2e^{-cr}$. For Lipschitz $\varphi$ this
bounds the difference of the two function values by $2e^{-cr}[\varphi]_{\Lip}$.
On the exceptional event we use $2\norm\varphi_\infty$ instead.
It follows that
\[
 |\Pc_0^r\varphi(x)-\Pc_0^r\varphi(y)|
 \le \E\bigl[|\varphi(S_rx)-\varphi(S_ry)|\bigr]
 \le 2e^{-cr}[\varphi]_{\Lip}+4\revision{C_r}\norm\varphi_\infty.
\]
Average over $y$ with law $\nu$. By stationarity the average of
$\Pc_0^r\varphi(y)$ is $\nu(\varphi)$, so the same bound holds for
$|\Pc_0^r\varphi(x)-\nu(\varphi)|$. This proves \eqref{eq:mixbound}.

For continuous $\varphi$, compactness gives uniform continuity. Given $\eps>0$,
choose $r$ large enough that points at distance at most $2e^{-cr}$ have
$\varphi$-values within $\eps$ of each other. The same argument gives
\[
 \norm{\Pc_0^r\varphi-\nu(\varphi)\one}_\infty
 \le \eps+4\revision{C_r}\norm\varphi_\infty.
\]
Since $\revision{C_r}\to0$, letting $r\to\infty$ and then $\eps\downarrow0$ proves the claim.
\end{proof}

\subsection{Central frequencies}

\begin{lemma}[Gaussian limit with a terminal weight]\label{lem:jointclt}
For $\varphi\in \Cc(\Proj^{d-1})$ and $0<R<\infty$,
\begin{equation}\label{eq:jointclt}
 \sup_{|u|\le R,\ x\in \Proj^{d-1}}\left|
 e^{-\mathrm{i}u\sqrt n\lambda_1}\Pc_{u/\sqrt n}^{n}\varphi(x)
      -e^{-\varrho^2u^2/2}\nu(\varphi)\right|\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:fourierkernel}, the expression to approximate is
$\E\bigl[e^{\mathrm{i}uY_n^x/\sqrt n}\varphi(S_nx)\bigr]$. We first treat the phase alone.
We then use the last few matrices to average the terminal weight.

\Step{Uniform convergence of the phase averages}
For each fixed $u$, Theorem~\ref{thm:clt} applied to $s\mapsto e^{\mathrm{i}us}$ gives
\[
 \E\bigl[e^{\mathrm{i}uY_n^x/\sqrt n}\bigr]\longrightarrow e^{-\varrho^2u^2/2}
 \qquad\text{uniformly in }x.
\]
To make this uniform in $u$ as well, fix $\eps>0$. Choose $A>0$ so large
that the limiting Gaussian assigns mass less than $\eps/2$ to
$\{|s|>A/2\}$. Apply the same theorem to a continuous function with values
in $[0,1]$ that vanishes on $[-A/2,A/2]$ and equals one outside $[-A,A]$.
For all large $n$ this gives
\[
 \sup_x\Prob\{|Y_n^x|>A\sqrt n\}<\eps.
\]
On $|Y_n^x|\le A\sqrt n$, changing $u$ to $u'$ changes the phase by at most
$A|u-u'|$. Elsewhere the change is at most two. Thus
\[
 \left|\E\bigl[e^{\mathrm{i}uY_n^x/\sqrt n}\bigr]-\E\bigl[e^{\mathrm{i}u'Y_n^x/\sqrt n}\bigr]\right|
 \le A|u-u'|+2\eps.
\]
Choose a finite grid in $[-R,R]$ so fine that each $u$ has a grid point
$u'$ with $A|u-u'|<\eps$ and with the two Gaussian values within $\eps$
of each other. For large $n$ the error at every grid point is below $\eps$,
uniformly in $x$. Comparing $u$ with $u'$ now bounds the error on the
whole interval by $5\eps$.

\Step{Averaging the terminal weight}
By linearity we can subtract $\nu(\varphi)$ from $\varphi$, since the
constant part is covered by the first step. Assume therefore that
$\nu(\varphi)=0$. We must show that the weighted expectation tends to zero.

Fix $r<n$. We retain the terminal line $S_nx$ and omit the last $r$
increments from the phase. By \eqref{eq:ident},
\[
 |Y_n^x-Y_{n-r}^x|\le\sum_{i=n-r+1}^n\bigl(\log N(g_i)+|\lambda_1|\bigr).
\]
Using $|e^{\mathrm{i}s}-e^{\mathrm{i}t}|\le|s-t|$ and $|u|\le R$, we obtain
\begin{equation}\label{eq:tail-phase}
 \left|\E\!\left[\bigl(e^{\mathrm{i}uY_n^x/\sqrt n}-e^{\mathrm{i}uY_{n-r}^x/\sqrt n}\bigr)
                   \varphi(S_nx)\right]\right|
 \le\frac{Rr\norm\varphi_\infty}{\sqrt n}
       \bigl(\E\bigl[\log N(g_1)\bigr]+|\lambda_1|\bigr).
\end{equation}
For fixed $r$ this tends to zero by \eqref{eq:moment}.

The shortened phase depends only on the first $n-r$ matrices. Averaging
over the last $r$ independent matrices first gives
\[
 \E\!\left[e^{\mathrm{i}uY_{n-r}^x/\sqrt n}\varphi(S_nx)\right]
 =\E\!\left[e^{\mathrm{i}uY_{n-r}^x/\sqrt n}\Pc_0^r\varphi(S_{n-r}x)\right].
\]
Its modulus is at most $\norm{\Pc_0^r\varphi}_\infty$. Thus, by
\eqref{eq:tail-phase},
\[
 \limsup_{n\to\infty}\sup_{|u|\le R,\,x}
 \left|\E\!\left[e^{\mathrm{i}uY_n^x/\sqrt n}\varphi(S_nx)\right]\right|
 \le \norm{\Pc_0^r\varphi}_\infty.
\]
The right-hand side tends to zero as $r\to\infty$ by Lemma~\ref{lem:mix}
and the assumption $\nu(\varphi)=0$.
\end{proof}

\section{Rank-one approximation and independent blocks}\label{sec:blocks}
The aim of this section is Proposition~\ref{prop:factor}, which reduces
the twisted operator to a product of scalar phase averages. For $g\in G$
let
\[
 \mathcal R(g):= \norm g\,u_gv_g^{\mathsf T},\qquad
 \mathcal R(g)z=\norm g\,\ip{v_g}z\,u_g .
\]
Whenever the output is nonzero, its direction is $[u_g]$, independently
of the input. This loss of dependence on the incoming direction is what
allows the phase averages to factor.

\subsection{A relative error estimate}
For positive integers $j,m$, let $k:= \lfloor n/(m+j)\rfloor$.
Group the first $k(m+j)$ factors of $S_n$ into $k$ pairs of blocks,
\begin{equation}\label{eq:blocksplit}
 S_n=H B_kA_k\cdots B_1A_1,\qquad H:= S_{n,k(m+j)}.
\end{equation}
In each pair $B_iA_i$, $A_i$ is the product of the first $j$ factors
in time order and $B_i$ the product of the next $m$. We replace $B_1$
first and proceed in time order. At the $i$th replacement the incoming
vector $z_i$ depends on the earlier blocks, while the map applied after
$B_i$ is
\begin{equation}\label{eq:postcomposition}
 Q_i:= S_{n,i(m+j)}=H B_kA_k\cdots B_{i+1}A_{i+1}.
\end{equation}
Fixing all the other blocks leaves us to compare $Qgz$ and
$Q\mathcal R(g)z$ for $g\sim\mu^{*m}$ and fixed $Q,z$.

There are two possible sources of large relative error. The vector $z$
may be nearly orthogonal to $v_g$, or $Q$ may strongly contract $u_g$.
In either case $\norm{Q\mathcal R(g)z}$ can be small. To control the
logarithm of the norm we therefore need more than the singular value
identity
\begin{equation}\label{eq:best}
 \norm{g-\mathcal R(g)}=s_2(g).
\end{equation}

Fix $\eta$ and $\theta$ such that
\[
 0<2\theta<\eta<\lambda_1-\lambda_2.
\]
For $m\ge1$ and nonzero $v,f\in V$, consider the three inequalities
\begin{equation}\label{eq:good}
 \frac{s_2(g)}{s_1(g)}\le e^{-\eta m},\qquad
 \frac{\norm{gv}}{\norm g\norm v}\ge e^{-\theta m},\qquad
 \frac{\norm{g^{\mathsf T}f}}{\norm g\norm f}\ge e^{-\theta m}.
\end{equation}
The first inequality controls the error in \eqref{eq:best}. The other
two will give lower bounds for the components of the input and output
in the relevant singular directions.

To estimate the exceptional probability, apply \eqref{eq:BQdev} with
\[
 a:= \min\{\theta/2,(\lambda_1-\lambda_2-\eta)/3\},
 \qquad \eps_m:= 4C_m(a).
\]
Outside a set of $\mu^{*m}$-measure at most $\eps_m$, the four deviations
are all smaller than $am$. On this event,
\begin{align*}
 \log\frac{s_2(g)}{s_1(g)}
 &=\log\norm{\wedge^2g}-2\log\norm g
 \le -m(\lambda_1-\lambda_2)+3am\le-\eta m,\\
 \min\!\left\{\log\frac{\norm{gv}}{\norm v},
              \log\frac{\norm{g^{\mathsf T}f}}{\norm f}\right\}
 &\ge m(\lambda_1-a)\ge\log\norm g-2am\ge\log\norm g-\theta m.
\end{align*}
Thus, for each pair of nonzero vectors $v,f$, the inequalities
\eqref{eq:good} hold simultaneously outside a set of $\mu^{*m}$-measure
at most $\eps_m$. The bound is uniform in $v,f$\revision{. By
Section~\ref{sec:preliminaries}, $\sum_{m\ge1}\eps_m<\infty$ and
$m\eps_m\to0$.}

Rank-one maps can annihilate a vector. To handle this case without
assigning a projective direction to zero, lift $\varphi$ to $V$ by
\begin{equation}\label{eq:lift}
 \Phi_{\xi,\varphi}(z):= \begin{cases}
 e^{\mathrm{i}\xi\log\norm z}\varphi([z]),& z\ne0,\\
 0,&z=0,
 \end{cases}
 \qquad z\in V.
\end{equation}
The lift is Borel and bounded by $\norm\varphi_\infty$ in modulus.
For unit $v$, \eqref{eq:fourierkernel} gives
$\E\bigl[\Phi_{\xi,\varphi}(S_nv)\bigr]=\Pc_\xi^n\varphi([v])$.

\begin{lemma}[One replacement]\label{lem:replacement}
Let $m\ge1$, $T>0$ and $\varphi\in\Lip(\Proj^{d-1})$. For every
linear map $Q:V\to V$, every $z\in V$ and every $|\xi|\le T$,
\begin{equation}\label{eq:replace}
 \int_G\big|\Phi_{\xi,\varphi}(Qgz)-\Phi_{\xi,\varphi}(Q\mathcal R(g)z)\big|\rd\mu^{*m}(g)
 \le C_T\norm\varphi_{\Lip}(\eps_m+e^{-(\eta-2\theta)m}).
\end{equation}
The constant $C_T$ is independent of $m,Q,z$ and $\xi$.
\end{lemma}
\begin{proof}
If $Q=0$ or $z=0$, both lifted values vanish. Otherwise we may take
$\norm z=1$, since rescaling $z$ by a nonzero real number $a$ multiplies
both values by the same phase $e^{\mathrm{i}\xi\log|a|}$. Write
\[
 p:= Qgz,\qquad q:= Q\mathcal R(g)z.
\]
By \eqref{eq:best}, $\norm{p-q}\le\norm Q\,s_2(g)$. To control the
logarithm in the lift, we need to compare this error with $\norm q$.

\Step{A lower bound after applying $Q$}
Let $w$ be a unit right singular vector of $Q$ for its largest singular
value. The corresponding left singular vector $w':= Qw/\norm Q$ satisfies
$Q^{\mathsf T}w'=\norm Q\,w$. Taking the component of $Qu$ along $w'$ gives
\begin{equation}\label{eq:Dtop}
 \norm{Qu}\ge|\ip{w'}{Qu}|=\norm Q\,|\ip w u|,\qquad u\in V.
\end{equation}
Since $\mathcal R(g)z=\norm g\,\ip{v_g}z\,u_g$, it follows that
\[
 \norm q\ge\norm Q\,\norm g\,|\ip{v_g}z|\,|\ip w{u_g}|.
\]
The two inner products measure how much of $z$ enters the leading
direction of $g$ and how much of $u_g$ enters that of $Q$.

Suppose \eqref{eq:good} holds with $v=z$ and $f=w$. Applying \eqref{eq:best} to $g$ and taking
transposes for the second estimate gives
\begin{align*}
 \norm g\,|\ip{v_g}z|
 &=\norm{\mathcal R(g)z}\ge\norm{gz}-s_2(g),\\
 \norm g\,|\ip w{u_g}|
 &=\norm{\mathcal R(g)^{\mathsf T}w}\ge\norm{g^{\mathsf T}w}-s_2(g).
\end{align*}
By \eqref{eq:good}, each absolute inner product is at least
$e^{-\theta m}-e^{-\eta m}\ge\tfrac12 e^{-\theta m}$ for all large $m$.
Consequently,
\[
 \norm q\ge\tfrac14\norm Q\,\norm g\,e^{-2\theta m},
 \qquad
 \norm{p-q}\le\norm Q\,\norm g\,e^{-\eta m}.
\]
In particular the relative error satisfies
\[
 r:= \frac{\norm{p-q}}{\norm q}\le4e^{-(\eta-2\theta)m}.
\]

\Step{From relative error to the lifted function}
Take $m$ large enough that $r\le1/2$. The reverse triangle inequality
gives $1-r\le\norm p/\norm q\le1+r$, so both vectors are nonzero and
\[
 \left|\log\frac{\norm p}{\norm q}\right|\le 2r.
\]
Their directions are close as well. Indeed, $p\wedge q=(p-q)\wedge q$ gives
\[
 d_{\Proj}([p],[q])\le\frac{\norm{p-q}}{\norm p}\le\frac r{1-r}\le 2r.
\]
Using these bounds for the phase and the terminal weight in \eqref{eq:lift},
respectively, we obtain
\[
 |\Phi_{\xi,\varphi}(p)-\Phi_{\xi,\varphi}(q)|
 \le 2r\bigl(T\norm\varphi_\infty+[\varphi]_{\Lip}\bigr).
\]

If any inequality in \eqref{eq:good} fails, we use the bound $2\norm\varphi_\infty$, which
also holds when either vector vanishes. This exceptional set has
probability at most $\eps_m$. Averaging over the two sets gives the bound
\[
 8e^{-(\eta-2\theta)m}\bigl(T\norm\varphi_\infty+[\varphi]_{\Lip}\bigr)
   +2\eps_m\norm\varphi_\infty.
\]
All thresholds on $m$ depend only on $\eta$ and $\theta$. Increasing $C_T$
to cover the finitely many smaller $m$ by the bound $2\norm\varphi_\infty$
proves \eqref{eq:replace} uniformly in $Q$ and $z$.
\end{proof}

\subsection{Factorization after replacement}
For $j\ge1$ and $\xi\in\R$ set
\begin{equation}\label{eq:Q}
 \mathsf L_j(\xi):=
 \sup_{x,y\in\Proj^{d-1}}\left|\E\bigl[e^{\mathrm{i}\xi\mathcal L(S_j,x,y)}\bigr]\right|.
\end{equation}
We assign the phase the value zero when the coefficient vanishes,
including at $\xi=0$. This agrees with \eqref{eq:lift}. In particular,
$\mathsf L_j(\xi)\le1$. For unit vectors $v,f$ the phase is
$e^{\mathrm{i}\xi\log|\ip f{S_jv}|}$ whenever the coefficient is nonzero.

\begin{example}[Two separating blocks]\label{ex:two}
For the first two pairs in \eqref{eq:blocksplit} and a unit vector $v$,
\begin{align*}
 \mathcal R(B_1)A_1v
 &=\norm{B_1}\ip{v_{B_1}}{A_1v}\,u_{B_1},\\
 \mathcal R(B_2)A_2\mathcal R(B_1)A_1v
 &=\norm{B_2}\norm{B_1}\ip{v_{B_2}}{A_2u_{B_1}}
   \ip{v_{B_1}}{A_1v}\,u_{B_2}.
\end{align*}
Both coefficients involve singular vectors of $B_1$. Conditionally on
$B_1,B_2$, the first coefficient depends only on $A_1$ and the second
only on $A_2$. Their phases can therefore be averaged independently.
\end{example}

\begin{proposition}[Separated blocks]\label{prop:factor}
\revision{Set $m:= \lfloor n^{4/5}\rfloor$. For each $T>0$ there is a constant
$C_T$ such that for all sufficiently large $n$, every integer $j\ge1$,
every $\varphi\in\Lip(\Proj^{d-1})$ and every $|\xi|\le T$,}
\begin{equation}\label{eq:factor}
 \norm{\Pc_\xi^n\varphi}_\infty\le
 \norm\varphi_\infty \mathsf L_j(\xi)^{\lfloor n/(m+j)\rfloor}
       +C_T\norm\varphi_{\Lip}\,n^{-3/5}.
\end{equation}
When $n<m+j$ we interpret the power of $\mathsf L_j(\xi)$ as the empty product $1$.
\end{proposition}
\begin{proof}
For each $j\ge1$ use the decomposition \eqref{eq:blocksplit}.
The blocks are independent, with $A_i\sim\mu^{*j}$,
$B_i\sim\mu^{*m}$ and $H\sim\mu^{*(n-k(m+j))}$.
If $k=0$, \eqref{eq:factor} follows from
$\norm{\Pc_\xi^n\varphi}_\infty\le\norm\varphi_\infty$. Assume $k\ge1$
and fix a unit vector $v$.

\Step{Replacing the $B_i$ one at a time}
Let $S_n^{(i)}$ denote the product after replacing $B_1,\ldots,B_i$ by
their rank-one approximations, with $S_n^{(0)}:= S_n$. At step $i$ we compare
\[
 S_n^{(i-1)}v=Q_i B_i z_i,\qquad
 S_n^{(i)}v=Q_i\mathcal R(B_i)z_i.
\]
Here $z_1:= A_1v$ and $z_i:= A_i\mathcal R(B_{i-1})z_{i-1}$ for $i>1$.
As in \eqref{eq:postcomposition}, $Q_i$ consists of the factors acting after $B_i$.

Hold every block except $B_i$ fixed. Then $z_i$ and $Q_i$ are fixed,
and $B_i$ still has law $\mu^{*m}$. Lemma~\ref{lem:replacement} bounds
the mean error over $B_i$ uniformly in these outside blocks, even if
$z_i=0$. Integrating over the outside blocks by Fubini's theorem gives
\[
 \E\Bigl[\big|\Phi_{\xi,\varphi}(S_n^{(i-1)}v)-\Phi_{\xi,\varphi}(S_n^{(i)}v)\big|\Bigr]
 \le C_T\norm\varphi_{\Lip}(\eps_m+e^{-(\eta-2\theta)m}).
\]
Summing the $k$ successive errors yields
\begin{equation}\label{eq:accum}
 \Bigl|\E\bigl[\Phi_{\xi,\varphi}(S_nv)\bigr]-\E\bigl[\Phi_{\xi,\varphi}(S_n^{(k)}v)\bigr]\Bigr|
 \le k C_T\norm\varphi_{\Lip}(\eps_m+e^{-(\eta-2\theta)m})
\le C'_T\norm\varphi_{\Lip}\,n^{-3/5}.
\end{equation}
\revision{Indeed, $k\le n/m=O(n^{1/5})$, while $m\eps_m\to0$ gives
$\eps_m+e^{-(\eta-2\theta)m}=o(n^{-4/5})$. More generally, for $m$ of
order $n^\alpha$ the total error is $o(n^{1-2\alpha})$ for fixed
$T,\varphi$, so $3/4\le\alpha<1$ suffices for an error of $o(n^{-1/2})$.}

\Step{Averaging the $A_i$}
Condition on $H,B_1,\ldots,B_k$. Put $w_1:= v$ and
$w_i:= u_{B_{i-1}}$ for $2\le i\le k$. These unit vectors are
fixed under the conditioning. Since
\[
 \mathcal R(B_i)A_iw_i
 =\norm{B_i}\ip{v_{B_i}}{A_iw_i}\,u_{B_i},
\]
iteration gives
\begin{equation}\label{eq:vectorfactor}
 S_n^{(k)}v=(Hu_{B_k})\prod_{i=1}^k
 \bigl(\norm{B_i}\ip{v_{B_i}}{A_iw_i}\bigr).
\end{equation}
When the coefficients are nonzero, the terminal line is $[Hu_{B_k}]$
and the logarithm of the norm is a sum. By \eqref{eq:coeffnormloss},
\[
 \Phi_{\xi,\varphi}(S_n^{(k)}v)=\Phi_{\xi,\varphi}(Hu_{B_k})
 \prod_{i=1}^k\left(e^{\mathrm{i}\xi\log\norm{B_i}}\,
 e^{\mathrm{i}\xi\mathcal L(A_i,[w_i],[v_{B_i}])}\right).
\]
If any coefficient vanishes, both sides are zero by the conventions in
\eqref{eq:lift} and \eqref{eq:Q}.

The $A_i$ are conditionally independent and each has law $\mu^{*j}$.
By Remark~\ref{rem:product-integration},
\begin{equation}\label{eq:block-integral}
 \begin{aligned}
 &\E\!\left[\Phi_{\xi,\varphi}(S_n^{(k)}v)\mid H,B_1,\ldots,B_k\right]\\
 &\qquad=\Phi_{\xi,\varphi}(Hu_{B_k})\prod_{i=1}^k
 \left(e^{\mathrm{i}\xi\log\norm{B_i}}
 \int_G e^{\mathrm{i}\xi\mathcal L(g,[w_i],[v_{B_i}])}\rd\mu^{*j}(g)\right).
 \end{aligned}
\end{equation}
By \eqref{eq:Q}, each integral has modulus at most $\mathsf L_j(\xi)$.
Taking absolute values after integration over the $A_i$ and averaging
over $H,B_1,\ldots,B_k$ therefore yields
\[
 \Bigl|\E\bigl[\Phi_{\xi,\varphi}(S_n^{(k)}v)\bigr]\Bigr|
 \le\norm\varphi_\infty\,\mathsf L_j(\xi)^k.
\]
Since $\E\bigl[\Phi_{\xi,\varphi}(S_nv)\bigr]=\Pc_\xi^n\varphi([v])$, taking the supremum
over unit vectors $v$ in \eqref{eq:accum} now gives \eqref{eq:factor}.
\end{proof}

\section{Cancellation of the coefficient phases}\label{sec:phase}

In \eqref{eq:factor} we need $\mathsf L_j(\xi)$ bounded away from one
while keeping $j$ short enough to fit many blocks into the product.
Near zero we choose $j$ so that $|\xi|\sqrt j$ is close to one. On a
compact band away from zero we choose one length for the entire band.

\subsection{Coefficients at the central limit scale}

By \eqref{eq:coeffnormloss}, the difference between $\mathcal L(S_j,x,y)$
and $\sigma(S_j,x)$ is $\log\delta(S_jx,y)$. We first estimate its
effect on the phase when $|\xi|\sqrt j$ is close to one.

\begin{lemma}[Frequencies tending to zero]\label{lem:small}
For $\xi\ne0$ set $j:= \lceil|\xi|^{-2}\rceil$. Then
$\mathsf L_j(\xi)\to e^{-\varrho^2/2}$ as $\xi\to0$.
In particular, there exist $0<\xi_0\le1$ and $0<q_0<1$ such that
$\mathsf L_j(\xi)\le q_0$ for $0<|\xi|<\xi_0$.
\end{lemma}
\begin{proof}
Put $u:= \xi\sqrt j$. By the choice of $j$,
$1\le u^2<1+\xi^2$, so $u^2\to1$ as $\xi\to0$. Applying
Lemma~\ref{lem:jointclt} with $\varphi=\one$ and this bounded parameter $u$ gives
\[
 \E\bigl[e^{\mathrm{i}\xi Y_j^x}\bigr]=e^{-\varrho^2u^2/2}+o(1)
 \longrightarrow e^{-\varrho^2/2}
 \qquad\text{uniformly in }x.
\]
We show that the centered log-coefficient has the same phase average
up to an error tending uniformly to zero.

\Step{Controlling the distance to the hyperplane}
Fix $x,y\in\Proj^{d-1}$. We estimate the probability that
$-\log\delta(S_jx,y)$ is large on the scale $\sqrt j$. For $h>0$, choose
$r_j:= \lfloor h\sqrt j/c\rfloor$, where $c$ is from \eqref{eq:BQtube}.
Then $r_j\to\infty$ and $1\le r_j\le j$ for large $j$.

Condition on the first $j-r_j$ matrices. The remaining product has
law $\mu^{*r_j}$ and acts on the line $S_{j-r_j}x$. Since
$cr_j\le h\sqrt j$, \eqref{eq:BQtube} gives, for every line $z$,
\[
 \mu^{*r_j}\{g:\delta(gz,y)\le e^{-h\sqrt j}\}
 \le\mu^{*r_j}\{g:\delta(gz,y)\le e^{-cr_j}\}\le \revision{C_{r_j}}.
\]
Taking $z=S_{j-r_j}x$ and averaging over the first $j-r_j$ matrices yields
\begin{equation}\label{eq:lossprob}
 \sup_{x,y}\Prob\{-\log\delta(S_jx,y)\ge h\sqrt j\}
 \le \revision{C_{r_j}}\longrightarrow0.
\end{equation}
The event includes every vanishing coefficient.

\Step{Comparing the phases}
Outside the event in \eqref{eq:lossprob}, the coefficient is nonzero and
\[
 e^{-\mathrm{i}j\lambda_1\xi}e^{\mathrm{i}\xi\mathcal L(S_j,x,y)}
 =e^{\mathrm{i}\xi Y_j^x}e^{\mathrm{i}\xi\log\delta(S_jx,y)}.
\]
The last factor differs from $1$ by at most $|\xi|h\sqrt j=|u|h$.
On the exceptional event both phases have modulus at most one. Thus
\[
 \left|e^{-\mathrm{i}j\lambda_1\xi}\E\bigl[e^{\mathrm{i}\xi\mathcal L(S_j,x,y)}\bigr]
       -\E\bigl[e^{\mathrm{i}\xi Y_j^x}\bigr]\right|
 \le |u|h+2\revision{C_{r_j}}.
\]
The bound is uniform in $x,y$. Let $\xi\to0$ and then $h\downarrow0$.
The two averages have the same limit, and the centering factor has
modulus one. Taking the supremum in \eqref{eq:Q} gives the asserted limit.
Since $\varrho>0$, any $q_0$ strictly between $e^{-\varrho^2/2}$ and $1$
works for sufficiently small $\xi_0$.
\end{proof}

\subsection{Comparison with an auxiliary law}\label{subsec:auxiliary}
For frequencies bounded away from zero we will need a positive lower
bound for the probability that a log-coefficient falls in a short
interval. We first state the result that provides such a bound under
an exponential moment assumption.

\begin{theorem}[Dinh--Kaufmann--Wu, {\cite[Theorem~B]{DKW24}}]\label{thm:DKWcoeff}
Let $\widetilde\mu$ be a probability measure on $G$ whose support
generates a strongly irreducible proximal closed semigroup. Suppose
$\int_G N(g)^\tau\rd\widetilde\mu(g)<\infty$ for some $\tau>0$.
Write $\widetilde\lambda_1$ and $\widetilde\varrho^2>0$ for its top
Lyapunov exponent and norm-cocycle variance. For each fixed bounded
closed interval $I$ of positive length,
\begin{equation}\label{eq:DKWcoeff}
 \sqrt j\,\widetilde\mu^{*j} \big\{g:t+\mathcal L(g,x,y)-j\widetilde\lambda_1\in I \big\}
 =\frac{\Leb(I)}{\widetilde\varrho\sqrt{2\pi}}
   e^{-t^2/(2\widetilde\varrho^2 j)}+o(1)
\end{equation}
as $j\to\infty$, uniformly in $t\in\R$ and $x,y\in\Proj^{d-1}$.
\end{theorem}

Our measure $\mu$ need only satisfy \eqref{eq:moment}. We obtain the
stronger moment condition by reweighting $\mu$ and compare the two
product laws at a fixed length.

\begin{lemma}[Domination of an auxiliary law]\label{lem:auxiliary}
Set
\[
 \beta:= \int_G N(g)^{-1}\rd\mu(g),\qquad
 \rd\widetilde\mu(g):= \beta^{-1}N(g)^{-1}\rd\mu(g).
\]
Then $0<\beta\le1$, and $\widetilde\mu$ is a probability measure with
the same support as $\mu$ and with
$\int_G N(g)\rd\widetilde\mu(g)=\beta^{-1}<\infty$. Moreover,
\begin{equation}\label{eq:domination}
  \mu^{*j}\ge \beta^j\widetilde\mu^{*j},\qquad j\ge1.
\end{equation}
\end{lemma}
\begin{proof}
Since $1\le N(g)<\infty$, the weight $N(g)^{-1}$ is strictly positive
and at most one. Its integral $\beta$ lies in $(0,1]$, and dividing by
$\beta$ gives a probability measure with the same null sets as $\mu$.
In particular, the two laws have the same support. The weight cancels
the factor $N(g)$ in the moment integral,
\[
 \int_G N(g)\rd\widetilde\mu(g)
 =\beta^{-1}\int_G N(g)N(g)^{-1}\rd\mu(g)=\beta^{-1}.
\]

Applying the change of measure to all $j$ factors, we obtain for every
Borel set $E\subset G$,
\begin{align*}
 \beta^j\widetilde\mu^{*j}(E)
  =\E\!\left[\one_E(S_j)\prod_{i=1}^j N(g_i)^{-1}\right] 
 \le \E[\one_E(S_j)]=\mu^{*j}(E),
\end{align*}
because the product of the weights is at most one.
\end{proof}

The two laws generate the same closed semigroup, so
Theorem~\ref{thm:DKWcoeff} applies to $\widetilde\mu$ with $\tau=1$.
The comparison in \eqref{eq:domination} preserves a positive lower
bound at any fixed $j$, even though $\beta^j$ can tend to zero as
$j\to\infty$.

\subsection{Cancellation on two separated arcs}
The next lemma turns separation of the phases into a quantitative
bound for their average. It also allows an atom at zero.
\begin{lemma}[Cancellation in the unit disc]\label{lem:arcs}
Let $Z$ be a complex random variable with $|Z|\le1$. Let $E_1,E_2$ be
Borel subsets of the closed unit disc separated by Euclidean distance
at least $\Delta>0$. If $\Prob\{Z\in E_i\}\ge p>0$ for $i=1,2$, then
$|\E[Z]|^2\le1-p^2\Delta^2$.
\end{lemma}
\begin{proof}
Let $Z'$ be an independent copy of $Z$. Expanding the square and using
independence gives
\[
 \tfrac12\E\bigl[|Z-Z'|^2\bigr]=\E\bigl[|Z|^2\bigr]-|\E[Z]|^2\le 1-|\E[Z]|^2.
\]
With probability at least $p^2$, $Z$ lies in $E_1$ and $Z'$ lies in $E_2$.
The reverse assignment has the same probability. These events are disjoint,
and on either one $|Z-Z'|\ge \Delta$. Hence
$\tfrac12\E\bigl[|Z-Z'|^2\bigr]\ge p^2\Delta^2$, which gives the claim.
\end{proof}

\begin{lemma}[A compact band separated from zero]\label{lem:annulus}
For every $0<\alpha\le T<\infty$ there exist an integer $j_*\ge1$ and a number $0<q_*<1$ such that
\[
  \sup_{\alpha\le|\xi|\le T}\mathsf L_{j_*}(\xi)\le q_*.
\]
\end{lemma}
\begin{proof}
Shifting a log-coefficient by $\pi/\xi$ reverses its phase, since
$e^{\mathrm{i}\xi(\pi/\xi)}=-1$. We use this to put positive probability on two
opposite arcs of the unit circle.

Fix $x,y\in\Proj^{d-1}$ and $\alpha\le|\xi|\le T$. Using the top
Lyapunov exponent $\widetilde\lambda_1$ of the auxiliary law in
Lemma~\ref{lem:auxiliary}, consider the centered phase
\[
 Z_j(g):= e^{\mathrm{i}\xi(\mathcal L(g,x,y)-j\widetilde\lambda_1)},
\]
with value zero when the coefficient vanishes. Centering rotates every
phase in \eqref{eq:Q} by the same angle, so it preserves the modulus of
the average.

\Step{Two separated arcs}
Set $b:= \pi/(3T)$. For $|\xi|\le T$, moving a distance at most $b$ from
the center of an interval changes the angle by at most $|\xi|b\le\pi/3$.
The centers $0$ and $\pi/\xi$ correspond to $1$ and $-1$, respectively.
Thus for $\alpha\le|\xi|\le T$,
\[
 \begin{aligned}
 \mathcal L(g,x,y)-j\widetilde\lambda_1\in[-b,b]
 &\quad\Longrightarrow\quad \operatorname{Re}Z_j(g)\ge\tfrac12,\\
 \mathcal L(g,x,y)-j\widetilde\lambda_1\in
   \left[\frac{\pi}{\xi}-b,\frac{\pi}{\xi}+b\right]
 &\quad\Longrightarrow\quad \operatorname{Re}Z_j(g)\le-\tfrac12.
 \end{aligned}
\]
The real parts alone separate the two arcs by at least one unit.

\Step{One block length for the whole band}
Both centers $h\in\{0,\pi/\xi\}$ satisfy $|h|\le\pi/\alpha$. For any such $h$, apply
\eqref{eq:DKWcoeff} with $I=[-b,b]$ and $t=-h$. Since the Gaussian
factor tends to one uniformly on this bounded range, we get
\[
 \sqrt j\,\widetilde\mu^{*j} \big
 \{g:\mathcal L(g,x,y)-j\widetilde\lambda_1\in[h-b,h+b] \big\}
 =\frac{2b}{\widetilde\varrho\sqrt{2\pi}}+o(1)
\]
uniformly in $h,x,y$. Choose $j_*$ large enough that the left-hand side
is at least half this limiting value for every $h,x,y$ in question.
By \eqref{eq:domination}, under the original law we then have
\[
 \Prob\big\{\mathcal L(S_{j_*},x,y)-j_*\widetilde\lambda_1\in[h-b,h+b]\big\}
 \ge c_*,\qquad
 c_*:= \beta^{j_*}\frac{b}{\widetilde\varrho\sqrt{2\pi j_*}}>0.
\]
Because $j_*$ is fixed, this lower bound is independent of the frequency
and the directions.

\Step{Cancellation}
Taking $h=0$ and $h=\pi/\xi$ gives probability at least $c_*$ for each
arc. Lemma~\ref{lem:arcs} with $\Delta=1$ now yields
\[
 \Bigl|\E\bigl[Z_{j_*}(S_{j_*})\bigr]\Bigr|\le q_*,\qquad q_*:= \sqrt{1-c_*^2}<1.
\]
The arcs are disjoint, so $c_*\le1/2$ and $q_*>0$. Taking the supremum
over $x,y$ and over the band proves the result.
\end{proof}

\section{Fourier estimates at the local scale}\label{sec:freq}
\subsection{A uniform estimate on compact frequency intervals}
Proposition~\ref{prop:factor} holds for every $j$ with the same
separating length $m$. We can therefore choose $j$ separately at each
frequency and integrate the resulting bound for the twisted operator.

\begin{proposition}[Uniform Fourier bound]\label{prop:envelope}
For each $T>0$ there exist $c_T,C_T>0$ such that, for $n\ge1$, $|\xi|\le T$ and $\varphi\in\Lip(\Proj^{d-1})$,
\begin{equation}\label{eq:envelope}
 \norm{\Pc_\xi^n\varphi}_\infty\le C_T\norm\varphi_{\Lip}
   \left(e^{-c_T n\xi^2}+e^{-c_T n^{1/5}}+n^{-3/5}\right).
\end{equation}
\end{proposition}
\begin{proof}
\revision{For large $n$, apply Proposition~\ref{prop:factor} with $m:= \lfloor n^{4/5}\rfloor$.}
Its estimate already gives the error term $C_T\norm\varphi_{\Lip}n^{-3/5}$.
With $k$ as in \eqref{eq:blocksplit}, it remains to bound
$\mathsf L_j(\xi)^k$, where $k= \lfloor\frac n{m+j} \rfloor$.
We choose $j$ to keep each factor uniformly below one, then estimate $k$.

\Step{Choosing the block length}
Take $\xi_0$ from Lemma~\ref{lem:small}, decreasing it if necessary so
that $\xi_0\le T$. Apply Lemma~\ref{lem:annulus} on the band
$\xi_0\le|\xi|\le T$ to obtain $j_*$ and $q_*$. The two lemmas give
\[
 \begin{array}{lll}
 0<|\xi|<\xi_0 & j:= \lceil|\xi|^{-2}\rceil
     & \mathsf L_j(\xi)\le q_0,\\[2pt]
 \xi_0\le|\xi|\le T & j:= j_*
     & \mathsf L_j(\xi)\le q_*.
 \end{array}
\]
Set $q:= \max\{q_0,q_*\}<1$. Then $\mathsf L_j(\xi)\le q$ in both ranges.

\Step{Counting the blocks}
In the first range $j\le2|\xi|^{-2}$ since $\xi_0\le1$. In the second
range $j_*$ is fixed, so $j_*\le n^{4/5}$ for large $n$. Thus a pair
of blocks has length at most
\[
 m+j\le4\max\{n^{4/5},|\xi|^{-2}\}.
\]
Dividing $n$ by this upper bound and allowing for the integer part gives
\[
 k\ge\tfrac14\min\{n^{1/5},n\xi^2\}-1.
\]
Since $0<q<1$, we may set $c_T:= \tfrac14\log(1/q)>0$ and conclude that
\[
 \mathsf L_j(\xi)^k\le q^k
 \le q^{-1}e^{-c_T\min\{n^{1/5},n\xi^2\}}
 \le q^{-1}\bigl(e^{-c_T n^{1/5}}+e^{-c_T n\xi^2}\bigr).
\]
Here the exponential involving the minimum is the larger of the two
exponentials on the right. Substitution in \eqref{eq:factor} proves
\eqref{eq:envelope} for $0<|\xi|\le T$ and large $n$.

For $\xi=0$ the Gaussian term equals one, so the elementary bound
$\norm{\Pc_\xi^n\varphi}_\infty\le\norm\varphi_\infty$ suffices.
The same bound covers the finitely many smaller $n$ after we increase
$C_T$ so that $C_T n^{-3/5}\ge1$ for those $n$.
\end{proof}

\subsection{Integrating the Fourier error}
\begin{proposition}[Integrated Gaussian approximation]\label{prop:Lone}
For $0<T<\infty$ and $\varphi\in\Lip(\Proj^{d-1})$,
\begin{equation}\label{eq:Lone}
 \sqrt n\int_{-T}^{T}\sup_{x\in\Proj^{d-1}}
 \left|e^{-\mathrm{i}n\lambda_1\xi}\Pc_\xi^n\varphi(x)
      -e^{-\varrho^2 n\xi^2/2}\nu(\varphi)\right|\rd\xi\longrightarrow0.
\end{equation}
\end{proposition}
\begin{proof}
Let $\mathcal E_n(\xi;\varphi)$ denote the supremum in \eqref{eq:Lone}.
By dominated convergence in \eqref{eq:fourierkernel}, the expression
inside the supremum is continuous in $(\xi,x)$. Compactness of
$\Proj^{d-1}$ therefore gives continuity of $\mathcal E_n$ in $\xi$.

Change variables to $u:= \sqrt n\,\xi$ in \eqref{eq:Lone}. We need to show that
\[
 \int_{|u|\le T\sqrt n}\mathcal E_n(u/\sqrt n;\varphi)\rd u\longrightarrow0.
\]
On each fixed interval $[-R,R]$, Lemma~\ref{lem:jointclt} gives
\[
 \int_{-R}^R\mathcal E_n(u/\sqrt n;\varphi)\rd u
 \le 2R\sup_{|u|\le R}\mathcal E_n(u/\sqrt n;\varphi)\longrightarrow0.
\]

For the remaining frequencies, the triangle inequality gives
\[
 \mathcal E_n(u/\sqrt n;\varphi)
 \le \norm{\Pc_{u/\sqrt n}^n\varphi}_\infty
      +|\nu(\varphi)|e^{-\varrho^2u^2/2}.
\]
For $|u|\le T\sqrt n$, Proposition~\ref{prop:envelope} gives
\[
 \mathcal E_n(u/\sqrt n;\varphi)
 \le C_{T,\varphi}\bigl(e^{-c_Tu^2}+e^{-\varrho^2u^2/2}
                  +e^{-c_T n^{1/5}}+n^{-3/5}\bigr).
\]
The last two terms are independent of $u$. Their contribution to the
integral is bounded by
\[
 2TC_{T,\varphi}\bigl(\sqrt n\,e^{-c_T n^{1/5}}+n^{-1/10}\bigr)
 \longrightarrow0.
\]
Integrating the two Gaussian terms over $|u|>R$ and using the estimate
on $[-R,R]$, we obtain
\[
 \limsup_{n\to\infty}\int_{|u|\le T\sqrt n}
      \mathcal E_n(u/\sqrt n;\varphi)\rd u
 \le C_{T,\varphi}\int_{|u|>R}
       \bigl(e^{-c_Tu^2}+e^{-\varrho^2u^2/2}\bigr)\rd u.
\]
The right-hand side tends to zero as $R\to\infty$.
\end{proof}

\section{Proof of the local limit theorem}\label{sec:llt}
\subsection{Fourier inversion}
We follow the approach of Le Page~\cite{LP} and Dinh, Kaufmann and
Wu~\cite[\S7]{DKW23}. We first prove the result for products
$\psi(s)\varphi(z)$ with $\widehat\psi$ compactly supported. This
restriction lets us apply Proposition~\ref{prop:Lone} on a fixed band.
We then bound a general target from above and below by finite sums of
such products.

Write $\Hh$ for the continuous functions $\psi\in L^1(\R)$ whose
Fourier transform has compact support. We use the convention
\[
 \widehat\psi(\xi):= \int_\R\psi(s)e^{-\mathrm{i}s\xi}\rd s,\qquad
 \psi(s)=\frac1{2\pi}\int_\R e^{\mathrm{i}s\xi}\widehat\psi(\xi)\rd\xi.
\]
The inversion formula applies since $\widehat\psi$ is continuous with
compact support and hence integrable. In particular,
$\norm\psi_\infty\le(2\pi)^{-1}\norm{\widehat\psi}_1$.

\subsection{Tensor products and arbitrary translates}
\begin{lemma}[Local limits for tensor products]\label{lem:tensors}
For $\psi\in\Hh$ and $\varphi\in\Lip(\Proj^{d-1})$,
\[
 \varrho\sqrt{2\pi n}\,\E\bigl[\psi(t+Y_n^x)\varphi(S_nx)\bigr]
 =e^{-t^2/(2\varrho^2 n)}\nu(\varphi)\int_\R\psi(s)\rd s+o(1)
\]
as $n\to\infty$, uniformly in $t\in\R$ and $x\in\Proj^{d-1}$.
\end{lemma}
\begin{proof}
Choose $T>0$ with $\supp\widehat\psi\subset[-T,T]$. Fourier inversion
expresses the expectation in terms of the operator estimated in
Proposition~\ref{prop:Lone}. Indeed, by \eqref{eq:fourierkernel},
\begin{equation}\label{eq:inversion}
 \E\bigl[\psi(t+Y_n^x)\varphi(S_nx)\bigr]
 =\frac1{2\pi}\int_{-T}^{T}e^{\mathrm{i}t\xi}\widehat\psi(\xi)
       e^{-\mathrm{i}n\lambda_1\xi}\Pc_\xi^n\varphi(x)\rd\xi.
\end{equation}
We may interchange integration and expectation because
$\norm\varphi_\infty|\widehat\psi(\xi)|$ is integrable.

\Step{Replacing the phase average by a Gaussian}
Let $G_n$ be a centered Gaussian of variance $\varrho^2 n$. Since
$\E\bigl[e^{\mathrm{i}\xi G_n}\bigr]=e^{-\varrho^2 n\xi^2/2}$, Fourier inversion also gives
\[
 \nu(\varphi)\E\bigl[\psi(t+G_n)\bigr]
 =\frac1{2\pi}\int_{-T}^T e^{\mathrm{i}t\xi}\widehat\psi(\xi)
       e^{-\varrho^2 n\xi^2/2}\nu(\varphi)\rd\xi.
\]
The two integrals have the same factor $e^{\mathrm{i}t\xi}\widehat\psi(\xi)$.
The difference between the remaining factors satisfies
\[
 \left|e^{-\mathrm{i}n\lambda_1\xi}\Pc_\xi^n\varphi(x)
       -e^{-\varrho^2 n\xi^2/2}\nu(\varphi)\right|
 \le \mathcal E_n(\xi;\varphi)
\]
for every $x$, by the definition of $\mathcal E_n$ in Section~\ref{sec:freq}.

Subtract the Gaussian integral from \eqref{eq:inversion} and multiply by
$\varrho\sqrt{2\pi n}$. Since $|e^{\mathrm{i}t\xi}|=1$, the triangle inequality gives
\begin{align*}
 &\varrho\sqrt{2\pi n}\left|
 \E\bigl[\psi(t+Y_n^x)\varphi(S_nx)\bigr]-\nu(\varphi)\E\bigl[\psi(t+G_n)\bigr]\right|\\
 &\qquad\le \frac{\varrho\sqrt n}{\sqrt{2\pi}}
    \int_{-T}^T|\widehat\psi(\xi)|\,\mathcal E_n(\xi;\varphi)\rd\xi\\
 &\qquad\le \frac{\varrho}{\sqrt{2\pi}}\norm{\widehat\psi}_\infty
    \sqrt n\int_{-T}^T\mathcal E_n(\xi;\varphi)\rd\xi.
\end{align*}
Proposition~\ref{prop:Lone} says precisely that the integral in the last
line tends to zero even after multiplication by $\sqrt n$. Since the
bound is independent of $t$ and $x$, the replacement error is $o(1)$
uniformly in both variables.

Since $t+G_n$ is Gaussian with mean $t$ and variance $\varrho^2 n$,
integrating $\psi$ against its density gives
\[
 \E\bigl[\psi(t+G_n)\bigr]
 =\frac{1}{\varrho\sqrt{2\pi n}}
   \int_{\R}\psi(s)e^{-(s-t)^2/(2\varrho^2 n)}\rd s.
\]
The density contributes the reciprocal of the normalizing factor.
Substitution in the preceding estimate yields
\[
 \varrho\sqrt{2\pi n}\,\E\bigl[\psi(t+Y_n^x)\varphi(S_nx)\bigr]
 =\nu(\varphi)\int_\R\psi(s)e^{-(s-t)^2/(2\varrho^2 n)}\rd s+o(1)
\]
uniformly in $t,x$.

\Step{Uniformity in the translate}
It remains to replace the Gaussian factor inside the integral by its
value at $s=0$, uniformly in $t$.
The derivative
\[
 \frac{\mathrm d}{\mathrm du}e^{-u^2/(2\varrho^2)}
 =-\frac{u}{\varrho^2}e^{-u^2/(2\varrho^2)}
\]
is bounded in absolute value by a constant $C_\varrho$. The arguments
$(t-s)/\sqrt n$ and $t/\sqrt n$ differ by $|s|/\sqrt n$ in absolute
value, regardless of $t$. Thus the mean value theorem gives
\[
 \left|e^{-(s-t)^2/(2\varrho^2 n)}-e^{-t^2/(2\varrho^2 n)}\right|
 \le C_\varrho\frac{|s|}{\sqrt n}.
\]
Both exponentials lie in $[0,1]$, so their difference is also bounded
by one in absolute value. Combining these bounds gives
\begin{align*}
 &\sup_{t\in\R}\left|\int_\R\psi(s)e^{-(s-t)^2/(2\varrho^2 n)}\rd s
      -e^{-t^2/(2\varrho^2 n)}\int_\R\psi(s)\rd s\right|\\
 &\qquad\le\int_\R|\psi(s)|
       \min\!\left\{1,\frac{C_\varrho|s|}{\sqrt n}\right\}\rd s.
\end{align*}
For each fixed $s$ the minimum tends to zero. The bound by one ensures
that the integrand is dominated by $|\psi(s)|$, which is integrable
because $\psi\in\Hh$. Dominated convergence now proves the claim, even
if $\int_{\R}|s|\,|\psi(s)|\rd s$ is infinite.
\end{proof}

\subsection{Compactly supported targets}

To extend Lemma~\ref{lem:tensors} to all compactly supported targets,
we must account for the factor $\sqrt n$ in \eqref{eq:jointllt}. A uniform
approximation with error $\eps$ gives only a bound of order
$\eps\sqrt n$. Following \cite[\S7]{DKW23}, we use an upper and a lower
approximation instead. Their gap can be measured in the Gaussian
integral, where the prefactor is at most one.

\begin{lemma}[Upper and lower approximations]\label{lem:brackets}
For every real $F\in \Cc_c(\R\times\Proj^{d-1})$ and $\eps>0$, there
exist an integer $m\ge1$ and finite sums
\[
 F^\pm(s,z):= \sum_{j=1}^{m+1}\psi_j^\pm(s)\varphi_j(z),
 \qquad \psi_j^\pm\in\Hh,\quad
 \varphi_j\in\Lip(\Proj^{d-1}),
\]
with real factors, such that
\begin{equation}\label{eq:brackets}
 F^-\le F\le F^+,\qquad
 \int_{\R\times\Proj^{d-1}}(F^+-F^-)\rd s\rd\nu(z)<\eps.
\end{equation}
\end{lemma}

\begin{proof}
We adapt the two approximation steps of \cite[Lemma~7.2]{DKW23} to $\Proj^{d-1}$.

\Step{Approximating on a compact set}
Choose $A>0$ so that $F(s,z)=0$ for $|s|>A$. Take a continuous
function $\chi$ with $0\le\chi\le1$, equal to one on $[-A,A]$ and
zero outside $[-A-1,A+1]$. Choose $\tau>0$ so small that
$2\tau\int_\R\chi(s)\rd s<\eps/2$.

On $[-A-1,A+1]\times\Proj^{d-1}$, finite sums of products of
continuous functions of $s$ and Lipschitz functions of $z$ form a real
algebra containing the constants and separating points. Indeed, the
coordinate $s$ separates distinct real arguments, and distance functions
separate distinct directions. By the Stone--Weierstrass theorem we can
therefore choose a sum
\[
 P(s,z):= \sum_{j=1}^m a_j(s)\varphi_j(z)
 \qquad\text{with}\qquad |P(s,z)-F(s,z)|<\tau
\]
on this compact set. We may assume $0\le\varphi_j\le1$ by splitting each
Lipschitz factor into its positive and negative parts and absorbing signs
and scale factors into $a_j$.

Since $\chi F=F$, the functions
\[
 H^\pm(s,z):= \chi(s)P(s,z)\pm\tau\chi(s),
\]
extended by zero outside the compact set, satisfy $H^-\le F\le H^+$
everywhere. As $\nu$ is a probability measure, their integrated gap is
\[
 \int_{\R\times\Proj^{d-1}}(H^+-H^-)\rd s\rd\nu(z)
 =2\tau\int_\R\chi(s)\rd s<\eps/2.
\]

\Step{Giving the scalar factors compact Fourier support}
Write $H^\pm(s,z)=\sum_{j=1}^{m+1}h_j^\pm(s)\varphi_j(z)$.
For $j\le m$ take $h_j^\pm:= \chi a_j$ extended by zero, and for the last
term take $h_{m+1}^\pm:= \pm\tau\chi$ and $\varphi_{m+1}:= \one$.
All $h_j^\pm$ are continuous and compactly supported.

By \cite[Lemma~2.4]{DKW23}, each real $h\in \Cc_c(\R)$ can be approximated
in $L^1(\R)$ from above and below by real functions in $\Hh$. The
normalization $\norm h_\infty\le1$ there follows by rescaling.
Use a lower approximation for each $h_j^-$ and an upper approximation
for each $h_j^+$, choosing
\[
 \psi_j^-\le h_j^-,\qquad h_j^+\le\psi_j^+,\qquad
 \norm{\psi_j^\pm-h_j^\pm}_1<\frac{\eps}{4(m+1)}.
\]
Since $0\le\varphi_j\le1$, the resulting sums satisfy
\[
 F^-\le H^-\le F\le H^+\le F^+,
 \qquad
 \int_{\R\times\Proj^{d-1}}|F^\pm-H^\pm|\rd s\rd\nu(z)
 \le\sum_{j=1}^{m+1}\norm{\psi_j^\pm-h_j^\pm}_1<\frac{\eps}{4}.
\]
Adding these two errors to the gap between $H^-$ and $H^+$ proves
\eqref{eq:brackets}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For real $F$ and $\eps>0$, choose $F^-,F^+$ as in
Lemma~\ref{lem:brackets}. Applying Lemma~\ref{lem:tensors} to each
term of the two finite sums gives
\[
 \varrho\sqrt{2\pi n}\,\E\bigl[F^\pm(t+Y_n^x,S_nx)\bigr]
 =e^{-t^2/(2\varrho^2 n)}
   \int_{\R\times\Proj^{d-1}}F^\pm(s,z)\rd s\rd\nu(z)+o(1)
\]
uniformly in $t,x$. Since $F^-\le F\le F^+$, the expectation of $F$
lies between those of $F^-$ and $F^+$. The same inequalities hold
for the integrals. By \eqref{eq:brackets}, the two limiting integrals
differ by less than $\eps$, and the Gaussian factor is at most one.
Consequently,
\begin{align*}
 \limsup_{n\to\infty}\sup_{t,x}
 &\bigg|\varrho\sqrt{2\pi n}\,\E\bigl[F(t+Y_n^x,S_nx)\bigr]\\
 &\qquad{}-e^{-t^2/(2\varrho^2 n)}
   \int_{\R\times\Proj^{d-1}}F(s,z)\rd s\rd\nu(z)\bigg|\le\eps.
\end{align*}
Letting $\eps\downarrow0$ proves \eqref{eq:jointllt} for real $F$.
Applying the result to the real and imaginary parts separately proves
it for complex $F$.
\end{proof}

\subsection{Interval probabilities}

\begin{proof}[Proof of Corollary~\ref{cor:interval}]
First assume that
$\varphi\ge0$. We approximate $\one_I$ from below and above by continuous
functions that work for all four choices of endpoints.

Fix $0<\eps<(b_2-b_1)/2$. Construct two piecewise linear
functions as follows.
\begin{itemize}
 \item For the lower bound, take $h^-_\eps:= 1$ on
 $[b_1+\eps,b_2-\eps]$ and $h^-_\eps:= 0$ outside $(b_1,b_2)$.
 \item For the upper bound, take $h^+_\eps:= 1$ on $[b_1,b_2]$
 and $h^+_\eps:= 0$ outside $(b_1-\eps,b_2+\eps)$.
\end{itemize}
In each case interpolate linearly across the two gaps of width $\eps$.
At each endpoint of $I$ the lower function is zero and the upper function
is one. Thus $h^-_\eps\le\one_I\le h^+_\eps$ whether or not the
endpoints belong to $I$. The two triangular pieces have total area $\eps$,
so
\[
 \int_\R h^-_\eps(s)\rd s=b_2-b_1-\eps,\qquad
 \int_\R h^+_\eps(s)\rd s=b_2-b_1+\eps.
\]

Multiplying the bounds by $\varphi(z)$ preserves their order.
Apply Theorem~\ref{thm:main} to $h^\pm_\eps(s)\varphi(z)$.
The two Gaussian terms are
\[
 (b_2-b_1\pm\eps)e^{-t^2/(2\varrho^2 n)}\nu(\varphi).
\]
Each differs from the main term in \eqref{eq:interval} by at most
$\eps\nu(\varphi)$, uniformly in $t$. Letting $n\to\infty$ and then
$\eps\downarrow0$ proves the claim for nonnegative $\varphi$.

For real $\varphi$, apply the result to its positive and negative parts
and subtract. For complex $\varphi$, apply the real case to the real
and imaginary parts separately.
\end{proof}

\filbreak

\section{Matrix coefficients}\label{sec:coefficients}

For $x,y$ represented by $v,f$, respectively, \eqref{eq:coeffnormloss} gives
\[
 \mathcal L(S_n,x,y)
 =\log\frac{|\ip f{S_nv}|}{\norm f\,\norm v}
 =\sigma(S_n,x)+\log\delta(S_nx,y).
\]
For each $z\notin y^\bot$, translation by $\log\delta(z,y)$ preserves
Lebesgue measure on $\R$. This suggests that the limiting measure in
Theorem~\ref{thm:main} should remain unchanged when $\sigma(S_n,x)$
is replaced by $\mathcal L(S_n,x,y)$. The difficulty is that
$\log\delta(z,y)$ tends to $-\infty$ as $z$ approaches $y^\bot$.
For a vanishing coefficient we use the convention
$F(-\infty,z):= 0$.

\begin{maintheorem}[Local limit theorem for matrix coefficients]\label{thm:coefficients}
Under \textup{(i)--(iii)}, for every $F\in \Cc_c(\R\times\Proj^{d-1})$,
\begin{equation}\label{eq:coeffjoint}
 \begin{aligned}
 &\varrho\sqrt{2\pi n}\,\E\bigl[F(t+\mathcal L(S_n,x,y)-n\lambda_1,S_nx)\bigr]\\
 &\qquad=e^{-t^2/(2\varrho^2 n)}
 \int_{\R\times\Proj^{d-1}}F(s,z)\rd s\rd\nu(z)+o(1)
 \end{aligned}
\end{equation}
as $n\to\infty$, uniformly in $t\in\R$ and $x,y\in\Proj^{d-1}$.
\end{maintheorem}

\begin{corollary}[Interval probabilities for matrix coefficients]\label{cor:coeffwindows}
Let $I$ be a bounded interval with endpoints $b_1<b_2$, and let
$\varphi\in \Cc(\Proj^{d-1})$. Under \textup{(i)--(iii)},
\begin{equation}\label{eq:coeffwindows}
 \varrho\sqrt{2\pi n}\,\E\!\left[\varphi(S_nx)
 \indic{\{t+\mathcal L(S_n,x,y)-n\lambda_1\in I\}}\right]=(b_2-b_1)e^{-t^2/(2\varrho^2 n)}\nu(\varphi)+o(1)
\end{equation}
as $n\to\infty$, uniformly in $t\in\R$ and $x,y\in\Proj^{d-1}$.
The interval may be open, closed or half-open.
\end{corollary}

\subsection{An estimate near a hyperplane}
The first step is to bound the contribution of directions close to
$y^\bot$ when the logarithm of the coefficient lies in a prescribed
interval. The interval restriction is essential for obtaining the
factor $n^{-1/2}$.

\begin{lemma}\label{lem:coeffloss}
Let $I:= [b_1,b_2]$ be a bounded interval. For $t\in\R$ and
$x,y\in\Proj^{d-1}$ set
\[
 \mathcal W_n:= \{t+\mathcal L(S_n,x,y)-n\lambda_1\in I\}.
\]
Then
\begin{equation}\label{eq:coeffloss}
 \lim_{R\to\infty}\limsup_{n\to\infty}\sup_{t,x,y}
 \sqrt n\,\Prob\bigl(\mathcal W_n\cap\{\delta(S_nx,y)<e^{-R}\}\bigr)=0.
\end{equation}
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:interval} applied to $[0,1]$ with $\varphi=\one$,
the probability that $t+Y_p^x$ belongs to a unit interval is bounded by
$C/\sqrt p$, uniformly in $t$ and $x$. Enlarging $C$ to cover the
finitely many small values of $p$, we obtain this bound for every
$p\ge1$. Covering a bounded interval $J$ by at most $1+\Leb(J)$ unit
intervals gives
\begin{equation}\label{eq:coeffcover}
 \sup_{t,x}\Prob\{t+Y_p^x\in J\}
 \le \frac{C(1+\Leb(J))}{\sqrt p}.
\end{equation}

Let $\mathcal F_p$ be the $\sigma$-algebra generated by $g_1,\ldots,g_p$.
For $1\le m\le n/2$ consider the exceptional event for the last $m$ factors,
\[
 \mathcal B_{n,m}:= \{|Y_n^x-Y_{n-m}^x|>m\}
       \cup\{\delta(S_nx,y)<e^{-cm}\},
\]
where $c$ is as in \eqref{eq:BQtube}. By the cocycle identity,
\[
 Y_n^x-Y_{n-m}^x=\sigma(S_{n,n-m},S_{n-m}x)-m\lambda_1,
 \qquad S_nx=S_{n,n-m}(S_{n-m}x).
\]
Conditionally on $\mathcal F_{n-m}$, the line $S_{n-m}x$ is fixed
and $S_{n,n-m}$ has law $\mu^{*m}$. The estimates \eqref{eq:BQdev}
and \eqref{eq:BQtube} are uniform in the initial line. Hence
\begin{equation}\label{eq:coeffconditional}
 \Prob(\mathcal B_{n,m}\mid\mathcal F_{n-m})\le a_m,
 \qquad a_m:= C_m(1)+\revision{C_m},\qquad
 \sum_{m\ge1}a_m<\infty.
\end{equation}

We next compare two lengths $1\le r<m\le n/2$. On $\mathcal W_n\setminus \mathcal B_{n,m}$,
\[
 t+Y_{n-m}^x
 =t+\mathcal L(S_n,x,y)-n\lambda_1
   -(Y_n^x-Y_{n-m}^x)-\log\delta(S_nx,y).
\]
The last two terms on the right belong to $[-m,m]$ and $[0,cm]$,
respectively. Thus
\begin{equation}\label{eq:coeffpreceding}
 \mathcal W_n\setminus \mathcal B_{n,m}
 \subset \{t+Y_{n-m}^x\in[b_1-m,b_2+(1+c)m]\}.
\end{equation}
The event on the right is $\mathcal F_{n-m}$-measurable and hence
$\mathcal F_{n-r}$-measurable. We can therefore condition on
$\mathcal F_{n-r}$ to estimate the probability of $\mathcal B_{n,r}$ while retaining
the interval restriction in \eqref{eq:coeffpreceding}. By
\eqref{eq:coeffconditional} and \eqref{eq:coeffcover},
\begin{align*}
 \Prob(\mathcal W_n\cap \mathcal B_{n,r}\cap \mathcal B_{n,m}^c)
 &\le a_r\,\Prob\{t+Y_{n-m}^x\in[b_1-m,b_2+(1+c)m]\}\\
 &\le \frac{C a_r(1+b_2-b_1+(2+c)m)}{\sqrt{n-m}}.
\end{align*}
Splitting $\mathcal W_n\cap \mathcal B_{n,r}$ according to whether $\mathcal B_{n,m}$ occurs and using
$n-m\ge n/2$, we obtain
\begin{equation}\label{eq:coeffiterate}
 \sqrt n\,\Prob(\mathcal W_n\cap \mathcal B_{n,r})
 \le \sqrt n\,\Prob(\mathcal W_n\cap \mathcal B_{n,m})+C_I m a_r.
\end{equation}

To sum the errors in \eqref{eq:coeffiterate}, choose for each $k\ge0$
an integer $m_k$ minimizing $a_j$ over $2^k\le j<2^{k+1}$. Since the
minimum is bounded by the average and $m_{k+1}<2^{k+2}$,
\[
 m_{k+1}a_{m_k}\le4\sum_{j=2^k}^{2^{k+1}-1}a_j.
\]
\revision{Fix $K\ge0$ and let $L$ be the least integer with $m_L\ge\sqrt n$.
For large $n$, $L>K$ and $m_L<4m_{L-1}<4\sqrt n\le n/2$.}
Since $\{\delta(S_nx,y)<e^{-cm_K}\}\subset \mathcal B_{n,m_K}$, iteration of
\eqref{eq:coeffiterate} with $r=m_k$ and $m=m_{k+1}$ gives
\begin{align*}
 \sqrt n\,\Prob\bigl(\mathcal W_n\cap\{\delta(S_nx,y)<e^{-cm_K}\}\bigr)
 &\le \sqrt n\,\Prob(\mathcal B_{n,m_L})+C_I\sum_{k=K}^{L-1}m_{k+1}a_{m_k}\\
 &\le \sqrt n\,a_{m_L}+4C_I\sum_{j\ge 2^K}a_j.
\end{align*}
\revision{By Section~\ref{sec:preliminaries}, $m a_m\to0$. Hence
$\sqrt n\,a_{m_L}\le m_L a_{m_L}\to0$ as $n\to\infty$.
The tail sum tends to zero as $K\to\infty$. Both bounds are uniform in $t,x,y$.}
This proves \eqref{eq:coeffloss} along $R=cm_K$, and monotonicity
in $R$ gives the assertion.
\end{proof}

\subsection{Truncation of the logarithmic singularity}
\begin{proof}[Proof of Theorem~\ref{thm:coefficients}]
Choose a bounded interval $I:= [b_1,b_2]$ such that
$\supp F\subset I\times\Proj^{d-1}$. For $R>0$ let
$\chi_R\colon[0,1]\to[0,1]$ be continuous, equal to zero on
$[0,e^{-R-1}]$, equal to one on $[e^{-R},1]$ and affine in between.
Define
\[
 F_{R,y}(s,z):=
 \begin{cases}
 \chi_R(\delta(z,y))F(s+\log\delta(z,y),z),&\delta(z,y)>0,\\
 0,&\delta(z,y)=0.
 \end{cases}
\]
The cutoff makes $F_{R,y}$ continuous across $y^\bot$. Wherever the
cutoff is nonzero, $-R-1\le\log\delta(z,y)\le0$. Consequently,
\[
 \supp F_{R,y}\subset [b_1,b_2+R+1]\times\Proj^{d-1}
 \qquad\text{for every }y\in\Proj^{d-1}.
\]
By \eqref{eq:coeffnormloss},
\begin{equation}\label{eq:coeffcut}
 F_{R,y}(t+Y_n^x,S_nx)
 =\chi_R(\delta(S_nx,y))F(t+\mathcal L(S_n,x,y)-n\lambda_1,S_nx).
\end{equation}

We claim that for fixed $R$ the conclusion of Theorem~\ref{thm:main}
holds uniformly over the family $\{F_{R,y}:y\in\Proj^{d-1}\}$.
Indeed, joint continuity in $(s,z,y)$ and the common compact support
imply that $y\mapsto F_{R,y}$ is continuous in the supremum norm.
Given $\eps>0$, compactness of $\Proj^{d-1}$ yields finitely many
$y_1,\ldots,y_\ell$ such that for every $y$ there is a $j$ with
$\norm{F_{R,y}-F_{R,y_j}}_\infty\le\eps$. For this $j$,
\begin{align*}
 &\varrho\sqrt{2\pi n}\,
 \Bigl|\E\bigl[F_{R,y}(t+Y_n^x,S_nx)\bigr]-\E\bigl[F_{R,y_j}(t+Y_n^x,S_nx)\bigr]\Bigr|\\
 &\qquad\le\varrho\sqrt{2\pi n}\,\eps\,
 \Prob\{t+Y_n^x\in[b_1,b_2+R+1]\}
 \le C_{I,R}\eps
\end{align*}
by \eqref{eq:coeffcover}. The corresponding Gaussian terms differ by at
most $(b_2-b_1+R+1)\eps$. Applying Theorem~\ref{thm:main} to the finite
family and then letting $\eps\downarrow0$ proves the claim.

For $z\notin y^\bot$, translation invariance of Lebesgue measure gives
\[
 \int_\R F_{R,y}(s,z)\rd s
 =\chi_R(\delta(z,y))\int_\R F(s,z)\rd s.
\]
Both sides vanish for $z\in y^\bot$. Thus, uniformly in $t,x,y$,
\begin{align*}
 \varrho\sqrt{2\pi n}\,\E\bigl[F_{R,y}(t+Y_n^x,S_nx)\bigr]=e^{-t^2/(2\varrho^2 n)}
   \int_{\R\times\Proj^{d-1}}\chi_R(\delta(z,y))F(s,z)\rd s\rd\nu(z)+o(1).
\end{align*}

It remains to remove $\chi_R$ from both sides. By \eqref{eq:coeffcut},
the error on the left is at most
\[
 \varrho\sqrt{2\pi n}\,\norm F_\infty\,
 \Prob\bigl(\mathcal W_n\cap\{\delta(S_nx,y)<e^{-R}\}\bigr),
\]
where $\mathcal W_n$ is the event in Lemma~\ref{lem:coeffloss}. On the right
the error is at most $\Leb(I)\norm F_\infty\,\nu\{z:\delta(z,y)<e^{-R}\}$.
For $R\ge c$ take $m:= \lfloor R/c\rfloor$. By stationarity and
\eqref{eq:BQtube},
\[
 \nu\{z:\delta(z,y)<e^{-R}\}
 =\int_{\Proj^{d-1}}\mu^{*m}\{g:\delta(gz,y)<e^{-R}\}\rd\nu(z)
 \le\revision{C_m},
\]
since $e^{-R}\le e^{-cm}$. Taking the limit superior as $n\to\infty$
and then letting $R\to\infty$, Lemma~\ref{lem:coeffloss} and
$\revision{C_m}\to0$ give \eqref{eq:coeffjoint}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:coeffwindows}]
Suppose first that $\varphi\ge0$. For $0<\eps<(b_2-b_1)/2$, the
continuous functions in the proof of Corollary~\ref{cor:interval}
satisfy
\[
 h^-_\eps\le\one_I\le h^+_\eps,\qquad
 \int_\R h^\pm_\eps(s)\rd s=b_2-b_1\pm\eps.
\]
These inequalities hold for every choice of endpoints. Apply
Theorem~\ref{thm:coefficients} to the functions
$(s,z)\mapsto h^\pm_\eps(s)\varphi(z)$. The two main terms differ from
the one in \eqref{eq:coeffwindows} by at most $\eps\nu(\varphi)$,
uniformly in $t,x,y$. Letting $n\to\infty$ and then $\eps\downarrow0$
proves the assertion. The general case follows by decomposing the real
and imaginary parts of $\varphi$ into their positive and negative parts.
\end{proof}

\section{The operator norm}\label{sec:opnorm}

\begin{maintheorem}[Local limit theorem for the operator norm]\label{thm:opnorm}
Under \textup{(i)--(iii)}, for every bounded interval $I$ with endpoints
$b_1<b_2$,
\begin{equation}\label{eq:opnorm}
 \varrho\sqrt{2\pi n}\,\Prob\{t+\log\norm{S_n}-n\lambda_1\in I\}
 =(b_2-b_1)e^{-t^2/(2\varrho^2 n)}+o(1)
\end{equation}
as $n\to\infty$, uniformly in $t\in\R$. The interval may be open,
closed or half-open.
\end{maintheorem}

The identity $\log\norm{S_n}=\sigma(S_n,[v_{S_n}])$ involves a
direction determined by the entire product. The uniformity in the
initial direction in Corollary~\ref{cor:interval} does not permit
this dependence. We shall replace $v_{S_n}$ by the leading right
singular vector $v_{S_m}$ of the initial product $S_m$. The remaining
product $S_{n,m}$ is independent of $S_m$, so the corollary applies
conditionally on $S_m$.

\subsection{Approximation by a singular direction of the initial product}
Recall the constants $\theta,\eta$ and the summable sequence $(\eps_m)$
from Section~\ref{sec:blocks}.

\begin{lemma}\label{lem:opapprox}
For every sufficiently large $m$ and every $n>m$,
\begin{equation}\label{eq:opapprox}
 \Prob\!\left\{\log\norm{S_n}-\log\norm{S_nv_{S_m}}>
                 2e^{-(\eta-\theta)m}\right\}\le \eps_m.
\end{equation}
\end{lemma}

\begin{proof}
Condition on $S_{n,m}$ and let $w$ be a unit right singular vector
corresponding to $\norm{S_{n,m}}$. Since $S_m$ is independent of
$S_{n,m}$, the first and third inequalities in \eqref{eq:good} hold
with $g=S_m$ and $f=w$ outside a set of conditional probability at
most $\eps_m$. Thus
\[
 s_2(S_m)\le e^{-\eta m}\norm{S_m},
 \qquad \norm{S_m^{\mathsf T}w}\ge e^{-\theta m}\norm{S_m}.
\]
By \eqref{eq:Dtop}, $\norm{S_n v}\ge
\norm{S_{n,m}}\,|\ip{w}{S_m v}|$ for every unit vector $v$.
Taking the supremum over $v$ gives
\[
 \norm{S_n}\ge\norm{S_{n,m}}\,\norm{S_m^{\mathsf T}w}
 \ge e^{-\theta m}\norm{S_{n,m}}\,\norm{S_m}.
\]
On the other hand, the rank-one map $S_{n,m}\mathcal R(S_m)$ has norm
$\norm{S_m}\,\norm{S_{n,m}u_{S_m}}=\norm{S_nv_{S_m}}$.
By the triangle inequality and \eqref{eq:best},
\[
 0\le\norm{S_n}-\norm{S_nv_{S_m}}
 \le\norm{S_{n,m}}\,s_2(S_m)
 \le e^{-\eta m}\norm{S_{n,m}}\,\norm{S_m}.
\]
Dividing by the lower bound for $\norm{S_n}$ yields
\[
 1-e^{-(\eta-\theta)m}\le
 \frac{\norm{S_nv_{S_m}}}{\norm{S_n}}\le1.
\]
For sufficiently large $m$, the conclusion follows from
$-\log(1-u)\le2u$ for $0\le u\le1/2$ and integration over $S_{n,m}$.
\end{proof}

\subsection{Conditioning on the initial product}
\begin{proof}[Proof of Theorem~\ref{thm:opnorm}]
\revision{Set $m:= \lfloor\sqrt n\rfloor$. Since $m/\sqrt n\to1$ and
$m\eps_m\to0$, the exceptional probability in Lemma~\ref{lem:opapprox}
is at most $\eps_m=o(n^{-1/2})$.}

Since $S_mv_{S_m}=\norm{S_m}u_{S_m}$, we have
\[
 t+\log\norm{S_nv_{S_m}}-n\lambda_1
 =t+\log\norm{S_m}-m\lambda_1
   +\sigma(S_{n,m},[u_{S_m}])-(n-m)\lambda_1.
\]
Conditionally on $S_m$, both the translate $t+\log\norm{S_m}-m\lambda_1$
and the initial line $[u_{S_m}]$ are fixed, and $S_{n,m}$ has law
$\mu^{*(n-m)}$. For every fixed bounded interval $J$ of positive
length, Corollary~\ref{cor:interval} with $\varphi=\one$ gives
\begin{align*}
 &\varrho\sqrt{2\pi(n-m)}\,
 \Prob\{t+\log\norm{S_nv_{S_m}}-n\lambda_1\in J\mid S_m\}\\
 &\qquad=\Leb(J)\exp\!\left(
 -\frac{(t+\log\norm{S_m}-m\lambda_1)^2}{2\varrho^2(n-m)}\right)+o(1).
\end{align*}
The error is uniform in $t$ and in the realization of $S_m$.
We may therefore integrate this identity over $S_m$.

To evaluate the resulting expectation, observe that
\eqref{eq:BQdev} implies
\[
 \frac{\log\norm{S_m}-m\lambda_1}{\sqrt{n-m}}
 =\frac{m}{\sqrt{n-m}}\,
   \frac{\log\norm{S_m}-m\lambda_1}{m}
 \longrightarrow0\qquad\text{in probability},
\]
since $m/\sqrt{n-m}$ is bounded. The function
$u\mapsto e^{-u^2/(2\varrho^2)}$ takes values in $[0,1]$ and has
derivative bounded in absolute value by $C_\varrho$, as in the proof of
Lemma~\ref{lem:tensors}. Hence
\begin{align*}
 &\sup_{t\in\R}\left|
 \E\!\left[\exp\!\left(-\frac{(t+\log\norm{S_m}-m\lambda_1)^2}{2\varrho^2(n-m)}\right)\right]
 -e^{-t^2/(2\varrho^2(n-m))}\right|\\
 &\qquad\le \E\!\left[\min\!\left\{1,
 \frac{C_\varrho|\log\norm{S_m}-m\lambda_1|}{\sqrt{n-m}}\right\}\right]
 \longrightarrow0.
\end{align*}
The last convergence follows because the integrand is bounded by one
and tends to zero in probability. Moreover, $1-e^{-u}\le u$ for $u\ge0$
gives
\[
 0\le e^{-t^2/(2\varrho^2 n)}-e^{-t^2/(2\varrho^2(n-m))}
 \le\frac{m}{n-m}\frac{t^2}{2\varrho^2 n}e^{-t^2/(2\varrho^2 n)}
 \le\frac{m}{e(n-m)}.
\]
Here we used $\sup_{u\ge0}ue^{-u}=1/e$. Since $n/(n-m)\to1$, we
conclude that, uniformly in $t$,
\begin{equation}\label{eq:opdirection}
 \varrho\sqrt{2\pi n}\,\Prob\{t+\log\norm{S_nv_{S_m}}-n\lambda_1\in J\}
 =\Leb(J)e^{-t^2/(2\varrho^2 n)}+o(1).
\end{equation}

\filbreak
Finally, fix $0<h<b_2-b_1$. For all sufficiently large $n$,
Lemma~\ref{lem:opapprox} and the choice of $m$ give
\[
 \Prob\!\left\{\log\norm{S_n}-\log\norm{S_nv_{S_m}}\ge h\right\}
 \le \eps_m=o(n^{-1/2}).
\]
Since $\norm{S_nv_{S_m}}\le\norm{S_n}$, outside this exceptional event
we have
\begin{align*}
 t+\log\norm{S_nv_{S_m}}-n\lambda_1\in(b_1,b_2-h)
 &\ \Longrightarrow\ t+\log\norm{S_n}-n\lambda_1\in I\\
 &\ \Longrightarrow\ t+\log\norm{S_nv_{S_m}}-n\lambda_1\in[b_1-h,b_2].
\end{align*}
After multiplication by $\varrho\sqrt{2\pi n}$ the exceptional event
contributes $o(1)$. The two outer intervals have lengths $b_2-b_1-h$
and $b_2-b_1+h$. Applying \eqref{eq:opdirection} to each of them and
using $e^{-t^2/(2\varrho^2 n)}\le1$, we obtain
\[
 \limsup_{n\to\infty}\sup_{t\in\R}
 \left|\varrho\sqrt{2\pi n}\,\Prob\{t+\log\norm{S_n}-n\lambda_1\in I\}
 -(b_2-b_1)e^{-t^2/(2\varrho^2 n)}\right|\le h.
\]
Letting $h\downarrow0$ proves \eqref{eq:opnorm}.
\end{proof}

\subsection*{Preparation note} A generative AI system was used to develop the block argument and prepare this research draft.
\revision{I have personally reviewed and revised the manuscript.}


\begin{thebibliography}{DKW24}
\bibitem[BQ16]{BQ} Y. Benoist and J.-F. Quint, \emph{Central limit theorem for linear groups}, Ann. Probab. \textbf{44} (2016), no.~2, 1308--1340. \href{https://doi.org/10.1214/15-AOP1002}{doi:10.1214/15-AOP1002}.
\bibitem[DKW23]{DKW23} T.-C. Dinh, L. Kaufmann and H. Wu, \emph{Random walks on $\SL_2(\C)$: spectral gap and limit theorems}, Probab. Theory Related Fields \textbf{186} (2023), nos.~3--4, 877--955. \href{https://doi.org/10.1007/s00440-023-01191-y}{doi:10.1007/s00440-023-01191-y}.
\bibitem[DKW24]{DKW24} T.-C. Dinh, L. Kaufmann and H. Wu, \emph{Berry--Esseen bound and local limit theorem for the coefficients of products of random matrices}, J. Inst. Math. Jussieu \textbf{23} (2024), no.~2, 705--735. \href{https://doi.org/10.1017/S1474748022000561}{doi:10.1017/S1474748022000561}.
\bibitem[LP82]{LP} {\'E}. Le Page, \emph{Th\'eor\`emes limites pour les produits de matrices al\'eatoires}, in \emph{Probability Measures on Groups} (Oberwolfach, 1981), Lecture Notes in Math. \textbf{928}, Springer, Berlin, 1982, 258--303. \href{https://doi.org/10.1007/BFb0093229}{doi:10.1007/BFb0093229}.
\end{thebibliography}
\end{document}